\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=30mm]{geometry}
\usepackage{mathtools,amssymb}
\usepackage{microtype}
\usepackage[unicode,hidelinks]{hyperref}
\usepackage{enumitem}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\D}{\mathbb D}
\newcommand{\B}{\mathbb B}

\newcommand{\M}{\mathcal M}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\sgn}{\operatorname{sgn}}

\newcommand{\Length}{\operatorname{Length}}
\newcommand{\Rea}{\operatorname{Re}}
\title[Area of extremal free boundary $k$-noids]{Area monotonicity and sharp asymptotics\\ for extremal free boundary $k$-noids}
\author{Xiangzhi Cao}
\thanks{Nanjing Xiaozhuang University. Email: \texttt{aaa7756kijlp@163.com}.}
\begin{document}
\begin{abstract}
For $k\geq3$, let $A_k$ be the area of a genus-zero free boundary minimal surface in the unit ball obtained by maximizing the normalized first Steklov eigenvalue for the marked prismatic action of $\Z/2\Z\times D_k$. Set $A_2$ equal to the area of the critical catenoid. We prove that $k(2\pi/A_k-1)$ is positive and strictly decreasing; in particular the area comparison conjectured by Karpukhin, Kusner, McGrath and Stern holds. We also obtain the asymptotic formula
\[
 2\pi-A_k=\frac{2\pi}{k}\exp\bigl(-k+H(1/k)\bigr)
 \bigl(1+O(e^{-k/8})\bigr),\qquad
 H(r)=2\sum_{n\geq1}\frac{r}{n(n-r)}.
\]
This gives a rigorous version, for the equivariant variational maxima, of the equatorial deficit predicted by Chen and Osting. The argument uses a decomposition of the full Steklov Rayleigh problem into symmetry sectors and the logarithmic equilibrium measures of two complementary arcs.
\end{abstract}
\maketitle

\section{The results}

Write $D_k$ for the dihedral group of order $2k$. For $k\geq3$, we use the marked surface $N_k$ of type
\[
 N_{\rho_1}(\Z/2\Z\times D_k,\rho_1\rho_2)
\]
in the notation of Karpukhin--Kusner--McGrath--Stern \cite{KKMS}. Its genus is zero and it has $k$ boundary components. The reflection $\tau$ interchanges two sheets; the group $D_k$ acts on each sheet. A description of this action in disk coordinates is given in Section~\ref{sec:disk}.

For a Riemannian metric $g$, let $\sigma_1(N_k,g)$ be the first positive Steklov eigenvalue on the full space of functions, not merely on invariant functions. Put
\[
 \Sigma_k=\sup_{g}\Length_g(\partial N_k)\sigma_1(N_k,g),
\]
where the supremum is over smooth metrics invariant under the marked action. By \cite[Example 5.34 and Theorem 9.15(7)]{KKMS}, this supremum is attained by a free boundary minimal embedding into $\B^3$ by first eigenfunctions. Denote its area by $A_k$. For such an embedding $X$, one has $\sigma_1=1$ for the induced metric and $\partial_\eta X=X$ on the boundary. Integration of $\Delta|X|^2=4$ therefore gives
\begin{equation}\label{eq:area}
 \Sigma_k=\Length(\partial N_k)=2A_k.
\end{equation}
In particular the area is independent of the choice of maximizing embedding. Let $A_2$ be the area of the critical catenoid.

\begin{theorem}\label{thm:order}
If $2\leq j<k$, then
\begin{equation}\label{eq:order}
 0<k\left(\frac{2\pi}{A_k}-1\right)
 <j\left(\frac{2\pi}{A_j}-1\right).
\end{equation}
In particular, for $k\geq2$,
\begin{equation}\label{eq:increment}
 A_{k+1}-A_k>\frac{A_k(2\pi-A_k)}{2\pi k+A_k}>0.
\end{equation}
If $T>0$ is the solution of $T\tanh T=1$, then for $k\geq3$,
\begin{equation}\label{eq:explicit}
 A_k>\frac{2\pi k}{k+2(T-1)}
 >\frac{10\pi k}{5k+2}.
\end{equation}
In particular $A_3>30\pi/17$.
\end{theorem}

Thus part (2) of \cite[Conjecture 1.19]{KKMS} holds, with the stronger comparison \eqref{eq:order}. We do not address part (1), concerning minimization among all free boundary minimal surfaces of the given topology.

For $0<r<1$ put
\begin{equation}\label{eq:H}
 H(r)=2\sum_{n=1}^{\infty}\frac{r}{n(n-r)}
      =2\sum_{m=1}^{\infty}\zeta(m+1)r^m.
\end{equation}

\begin{theorem}\label{thm:asymp}
As $k\to\infty$,
\begin{align}
 2\pi-A_k
 &=\frac{2\pi}{k}e^{-k+H(1/k)}\bigl(1+O(e^{-k/8})\bigr)\label{eq:sharp}\\
 &=\frac{2\pi e^{-k}}{k}
 \left(1+\frac{\pi^2}{3k}
 +\frac{2\zeta(3)+\pi^4/18}{k^2}+O(k^{-3})\right).
 \label{eq:expansion}
\end{align}
Consequently,
\begin{equation}\label{eq:ratio}
 \lim_{k\to\infty}\frac{A_{k+1}-A_k}{2\pi-A_k}=1-e^{-1}.
\end{equation}
\end{theorem}

The bounds of Karpukhin--McGrath--Stern \cite{KMS} give exponential control of the deficit. Chen--Osting \cite{CO} predict the leading equatorial scale $2\pi e^{-k}/k$ for area (their Steklov deficit is twice the area deficit). The shifted Fourier multipliers which enter our correction also occur in the Green function used by Folha--Pacard--Zolotareva \cite[Section 4]{FPZ}. Formula \eqref{eq:sharp} includes the correction in the exponent. The result concerns the marked variational maxima, and requires no identification of these surfaces with the examples obtained by numerical or gluing constructions.

The proof has two independent parts. First, the passage to a disk turns the spectral problem into two one-period quotients. The strict sign of a Fourier form at a minimizing trace allows comparison between indices. Second, logarithmic potentials of complementary arcs furnish a trial density and an obstruction valid at every maximizing density. The matching of these estimates determines the deficit.

\section{The disk model}\label{sec:disk}
\subsection{The marked action}

\begin{lemma}\label{lem:sheets}
The closure of each component of $N_k\setminus\operatorname{Fix}(\tau)$ is a disk. Its boundary consists of $k$ free arcs alternating with $k$ seams. The group $D_k$ preserves each disk. The surface is obtained by identifying corresponding seams of two oppositely oriented disks.
\end{lemma}

\begin{proof}
Use the chamber description in \cite[Sections 5.8--5.9]{KKMS}. In the spherical triangle for $\Z/2\Z\times D_k$, the sides have labels $\rho_1,\rho_2,\rho_3$, and the angle at the intersection of $\rho_2$ and $\rho_3$ is $\pi/k$. The term $\rho_1\rho_2$ in the type replaces that corner of the triangle at which $\rho_1$ and $\rho_2$ meet by a $\tau$-edge. On passing to $N_{\rho_1}$ the $\rho_1$-edge is free. The resulting chamber has four edges with cyclic labels
\[
 \rho_2,\quad \tau,\quad \rho_1,\quad \rho_3.
\]
Unfolding it across the radial mirrors produces $2k$ chambers meeting at the rotation center. The $\tau$-edges occur in pairs joined across a $\rho_2$-mirror, while the free edges occur in pairs across a $\rho_3$-mirror. The result is the first disk. Reflection in $\tau$ gives the second.

Conversely a sector of a disk, bounded by consecutive reflection radii and with a switch between a seam and a free arc, has the same labeled chamber. The chamber identifications can be taken in smooth mirror coordinates near vertices, extended along edge collars, and then over the interior disk. Reflecting across the collars yields an identification of the marked actions. At a switch the smooth boundary chart is the square-root chart described below. Thus the disk description uses the given marked action, not just an abstract group isomorphic to it.
\end{proof}

For clarity, the formula of \cite[Example 5.34]{KKMS} gives, when there are boundary components of type $k(2e_1+v_{12}+v_{13})>0$,
\[
 b=k(2e_1+v_{12}+v_{13}),\qquad
 \gamma=k(2f+e_2+e_3)+v_{23}.
\]
The conditions $b=k$ and $\gamma=0$ for $k>2$ force precisely the indicated type, up to interchanging the two radial mirrors. This type meets the hypotheses of \cite[Theorem 9.15(7)]{KKMS}.

\subsection{Densities and the Rayleigh quotient}

Set $\T=\R/(2\pi\Z)$ and normalize its measure by $\dd m=\dd t/(2\pi)$. Fix $0<\alpha<\pi$, and put
\[
 I=(-\alpha,\alpha),\qquad F=\T\setminus I,\qquad
 J_j=\{\theta\in\T:j\theta\in I\}.
\]
An admissible density $h$ is a real nonnegative function, defined up to equality almost everywhere, which vanishes on $I$, is smooth and positive in the interior of $F$, and has integral one with respect to $m$. At either endpoint on the free side, if $d$ denotes the angular distance to that endpoint, require
\begin{equation}\label{eq:endpoint}
 h=d^{-1/2}b_0(d),\qquad b_0\in C^\infty([0,\varepsilon)),\qquad b_0(0)>0.
\end{equation}
The functions $b_0$ at the two endpoints need not coincide. In particular $h\in L^p$ for $1<p<2$. For the dihedral problem require in addition that $h(-t)=h(t)$.

Glue two copies of $\D$ along the closures of the corresponding arcs of $J_j$. For a pair of functions $u_+,u_-\in H^1(\D)$ with equal traces on $J_j$, use the energy
\[
 \sum_{\pm}\int_{\D}|\nabla u_\pm|^2\dd x
\]
and boundary measure $h(j\theta)\dd\theta$ on each copy. The total boundary mass is $4\pi$. Denote by $s_j(I,h)$ the infimum of the energy divided by the sum of the squared boundary norms, over pairs of total weighted mean zero and positive squared norm.

\begin{proposition}\label{prop:realization}
Put $a_k=A_k/(2\pi)$. For $k\geq3$,
\begin{equation}\label{eq:max}
 a_k=\frac{\Sigma_k}{4\pi}
 =\max_{\alpha,h} s_k(I,h),
\end{equation}
where $h$ runs through the even admissible densities. For $j=2$ there are even admissible data for which $s_2(I,h)=a_2=1/T$.

If the radial reflections are omitted, the corresponding problem for the group generated by $\tau$ and the rotation is described by the same quotient without the evenness requirement.
\end{proposition}

\begin{proof}
\emph{From a metric to disk data.}
Rescale the metric to total boundary length $4\pi$. By Lemma~\ref{lem:sheets} its sheet is a disk with corners at the switches. At a switch take a boundary isothermal coordinate $\xi$ vanishing there, with the physical boundary on the real axis. The orientation-reversing isometry $\tau$ acts anticonformally, reverses the boundary tangent and fixes the inward normal. The holomorphic coordinate
\[
 z=\tfrac12(\xi-\overline{\xi\circ\tau})
\]
has nonzero derivative and satisfies $z\circ\tau=-\bar z$. The sheet is a quadrant in the $z$-coordinate. The map $z\mapsto z^2$ straightens it to a half-plane. At interior points of seams ordinary reflection charts suffice.

The straightened sheet is a smooth conformal disk with boundary. Doubling it conformally across the boundary and applying uniformization on the sphere gives a disk coordinate, with nonvanishing derivative in the straightened boundary charts. The finite rotation group acts by disk automorphisms; it has a common fixed point in the interior, which we send to zero. This follows also by conjugating a finite-order disk automorphism to a rotation. The radial mirrors preserve that center and act as reflections in diameters. Centering one seam at $1$ makes the seams exactly $J_j$. Rotation invariance gives a single-period boundary density, and reflection gives its evenness when imposed.

To determine its behavior at a switch, use the signed angular coordinate pointing into the free side. On the straightened boundary its positive distance $d$ is $F_0(z^2)$, where $F_0(0)=0$ and $F_0'(0)>0$ after choosing the sign. On the physical boundary the signed variable $x=\pm\sqrt d$ is a smooth coordinate: in the real boundary chart it equals $z\sqrt{F_0(z^2)/z^2}$ up to sign. In this coordinate $\tau$ acts by $x\mapsto-x$. The boundary arclength is $c(x)|\dd x|$ with $c$ positive, smooth and even. A smooth even function of $x$ is a smooth function of $x^2$ on the half-line. Since $|\dd\theta|=2|x||\dd x|/j$, this gives \eqref{eq:endpoint}. The boundary normalization is exactly $\int h\dd m=1$.

\emph{From disk data to a metric.}
Glue the indicated arcs, including their endpoints. The result is oriented, has $j$ boundary circles, and Euler characteristic $2-j$ (each of the $j$ intervals of identification contributes one to the Euler characteristic subtracted in gluing). Thus it has genus zero. Near a switch, two half-disks glued on the seam form a slit disk in the straightened coordinate. Its square root defines a smooth half-disk chart with physical boundary parametrized by $x=\pm\sqrt d$. The density on this boundary is
\[
 h(j\theta)|\dd\theta|=\frac{2}{j}b_0(x^2)|\dd x|,
\]
hence is smooth and positive across the switch. The conformal and anticonformal group actions extend through these charts by reflection (and, at the switch, removability). By the labeled chamber description this is the required smooth marked surface. Take a smooth compatible metric in its conformal class and average over the finite group. The resulting metric is still conformal to the original one, since every pullback is a positive scalar multiple. On the boundary, the prescribed density divided by the resulting arclength is smooth, positive and invariant. Extend its logarithm smoothly to the surface and average the extension. Multiplication of the metric by the exponential of twice this extension gives precisely the prescribed arclength, without altering the two-dimensional Dirichlet energy. The argument needs no radial reflection when the evenness condition is omitted.

\emph{Equality of the energy spaces.}
On open seams, the $H^1$ gluing criterion is equality of traces. Off the switches the disk and the surface charts are conformal. Near a switch the change of variables $t=z^2$ preserves Dirichlet energy away from the origin. The pullback of an $H^1$ disk function is locally square integrable, since its squared norm is bounded by a constant times
\[
 \int |u(t)|^2|t|^{-1}\dd A(t)<\infty.
\]
Indeed $|t|^{-1}$ is locally in $L^s$ for $1<s<2$, and planar $H^1$ embeds into every finite $L^q$. In the reverse direction the Jacobian $4|z|^2$ is bounded. These observations give finite energy and square integrability on the punctured charts in both directions. No extra value condition occurs at the switch: a radial cutoff which is zero for $|z|\leq\varepsilon^2$, one for $|z|\geq\varepsilon$, and linear in $\log|z|$ in between has Dirichlet energy $O(|\log\varepsilon|^{-1})$. For bounded functions it removes the puncture at arbitrarily small $H^1$ cost; truncation gives the same assertion for general $H^1$ functions. The same argument works on a half-disk. This proves the required correspondence of the energy spaces. The weighted boundary norms and means are well defined and continuous under trace convergence, by $h\in L^p$, $p>1$, and the embedding of $H^{1/2}(\T)$ into all finite $L^q$. Thus the normalized first eigenvalue equals $s_j$, after the length normalization. Equation~\eqref{eq:area} and attainment imply \eqref{eq:max}.

\emph{The index $2$.}
The critical catenoid has conformal coordinates
\[
 X(u,\phi)=c(\cosh u\cos\phi,\cosh u\sin\phi,u),
 \qquad -T\leq u\leq T,
\]
with $T\tanh T=1$ and $c\cosh T=1/T$. Both boundary measures are $\dd\phi/T$ and the area is $2\pi/T$. The first eigenvalue for this measure on the flat cylinder is one: the zero angular mode $u$ gives one, and for angular frequency $n\geq1$ the two values are $Tn\tanh(nT)$ and $Tn\coth(nT)$, both at least one. The reflection $\phi\mapsto-\phi$ cuts the cylinder into two sheets; $u\mapsto-u$ and $\phi\mapsto\pi-\phi$ generate $D_2$ on a sheet. The two meridians are the seams. The construction above after rescaling the total boundary length to $4\pi$ gives $s_2=1/T$. No assertion about attainment for an unrelated marked action at $2$ is needed.
\end{proof}

\section{The two spectral branches}

For a trace $v(t)=\sum_{n\in\Z}v_ne^{int}\in H^{1/2}(\T;\C)$ define
\[
 D(v)=\sum_{n\in\Z}|n||v_n|^2,\quad
 B_h(v)=\int h|v|^2\dd m,\quad
 E_{j,r}(v)=\sum_{n\in\Z}|jn+r||v_n|^2.
\]
Set $E_j=E_{j,1}$; the Hermitian forms obtained by polarization are linear in the first argument. A harmonic disk extension has energy $2\pi D(v)$, and minimizes energy among extensions of its trace. Define three infima, in each case restricting to positive denominator:
\begin{equation}\label{eq:quotients}
 \nu_D=\inf_{v|_I=0}\frac{D(v)}{B_h(v)},\qquad
 \nu_N=\inf_{\int hv\dd m=0}\frac{D(v)}{B_h(v)},\qquad
 \mu_j(r)=\inf_v\frac{E_{j,r}(v)}{B_h(v)},\quad
 \mu_j=\mu_j(1).
\end{equation}
The vanishing condition on $I$ is in the almost-everywhere sense. Dependence on $(I,h)$ is suppressed.

\begin{lemma}\label{lem:branches}
For $j\geq2$ and every admissible density (not necessarily even),
\begin{equation}\label{eq:branches}
 s_j(I,h)=\min(j\nu_D,\mu_j),\qquad
 0<\mu_j<1,\qquad \mu_j<j\nu_N.
\end{equation}
If $v=a+w$ is a minimizer of $\mu_j$, with $a=v_0$ and $w_0=0$, then
\begin{equation}\label{eq:J}
 E_j(v)=|a|^2+jD(w)+J(w),\qquad
 J(w):=\sum_{n\ne0}\sgn(n)|w_n|^2<0.
\end{equation}
\end{lemma}

\begin{proof}
All three infima at $r=1$ are attained and positive. In fact a bound for $D(v)$ bounds $w=v-v_0$ in $H^{1/2}$. In the Dirichlet problem the constant $v_0$ is determined by averaging $-w$ over $I$, of positive measure; in the mean-zero problem it is $-\int hw\dd m$. Both averages are bounded linear functionals of $w$. In the character problem with $0<r<j$, the multipliers are bounded below by $c_{j,r}(1+|n|)$ with $c_{j,r}>0$. In each case normalize $B_h(v)=1$ and use weak compactness in $H^{1/2}$ and its compact embedding into every finite $L^q$. H\"older's inequality gives convergence in $L^2(h\dd m)$. The constraints are closed, and the energy is weakly lower semicontinuous. These facts give attainment; the only possible zero-energy traces in the constrained problems are constants and are excluded by the constraints and the normalization. The character form is coercive.

The quotient on the double disk decomposes first into the even and odd spaces for $\tau$. In the even space there is no seam condition and the total weighted mean must vanish. In the odd space the trace vanishes on the seam and the total weighted mean is automatically zero. The factors two from the two sheets cancel. Complexifying real functions does not change the first infimum, since the energy, norm and zero-mean condition split into real and imaginary parts.

Projection to characters of the order-$j$ rotation is orthogonal for both energy and boundary norm, because the weight is rotation invariant. In the trivial character the traces have the form $v(j\theta)$ and the odd and even infima are $j\nu_D$ and $j\nu_N$. In character $r$, $1\leq r\leq j-1$, the traces are $e^{ir\theta}v(j\theta)$; their total weighted mean is zero by rotation. The unconstrained even infimum is $\mu_j(r)$, while the odd seam condition can only increase it. This decomposition is valid for zero-norm summands too, since such summands contribute nonnegative energy and no denominator. It follows that $s_j$ is the minimum of these sector infima.

On the interval $0\leq r\leq j$ each multiplier $|jn+r|$ is affine in $r$; therefore $\mu_j(r)$, an infimum of affine functions on the normalized set $B_h=1$, is concave. The map $v\mapsto e^{-it}\bar v$ replaces frequency $n$ by $-n-1$ and preserves $B_h$; since $|j(-n-1)+j-r|=|jn+r|$, it interchanges the quotients at $r$ and $j-r$. Thus $\mu_j(r)=\mu_j(j-r)$ and the smallest nontrivial character value is $\mu_j$. The constant trace gives $\mu_j\leq1$. Equality would make $1$ a minimizer; its Euler equation against all Fourier polynomials gives $h=1$ as a distribution, impossible on the open seam. Hence $\mu_j<1$.

For $n\ne0$, $|jn+1|=j|n|+\sgn(n)$; this proves the equality in \eqref{eq:J}. Conjugation preserves $B_h$ and reverses $J$, so a minimizer must have $J\leq0$. If equality holds, $v$ and $\bar v$ both minimize the same quotient. Their Euler equations, conjugating the second one, imply
\[
 (|jn+1|-|jn-1|)v_n=0\qquad(n\in\Z).
\]
For $n\ne0$ the multiplier is $2\sgn(n)$. Hence $v$ is constant, contrary to $\mu_j<1$. This proves the strict sign.

Finally take a real minimizer $v=a+w$ for $\nu_N$; such a minimizer exists by splitting real and imaginary parts. Since $\int hv\dd m=0$ and $\int h\dd m=1$,
\[
 B_h(w)=B_h(v)+|a|^2,\qquad E_j(w)=jD(v).
\]
The first identity uses the weighted mean, and the second uses the vanishing of $J(w)$ for a real trace. In particular $B_h(w)>0$ and $\mu_j\leq j\nu_N$. Equality would force $w$ to minimize $\mu_j$ with $J(w)=0$, which has just been excluded. This eliminates the trivial even sector and proves \eqref{eq:branches}.
\end{proof}

\begin{proposition}\label{prop:rescale}
For fixed $(I,h)$ and integers $2\leq j<\ell$,
\[
 j(s_j^{-1}-1)>\ell(s_\ell^{-1}-1)>0.
\]
\end{proposition}

\begin{proof}
Take a minimizer $v=a+w$ of $\mu_\ell$, normalized by $B_h(v)=1$, and put $\lambda=\mu_\ell$, $p=\ell/j$. The equation
\[
 E_\ell(u,v)=\lambda B_h(u,v)
\]
tested with $u=1$ gives $|a|^2=\lambda^2|\int hv\dd m|^2\leq\lambda^2$. In particular $|a|^2<\lambda$, since $0<\lambda<1$.

Set $z=a+pw$ and $R=E_\ell(z,v)$. By \eqref{eq:J},
\[
 R=|a|^2+p(\lambda-|a|^2)>0,qquad
 E_j(z)-R=p(p-1)J(w)<0.
\]
The Euler equation and Cauchy--Schwarz give $B_h(z)\geq |B_h(z,v)|^2=R^2/\lambda^2>0$. Since $E_j(z)>0$, we obtain
\begin{align*}
 \frac1{\mu_j}
 &\geq\frac{B_h(z)}{E_j(z)}
 >\frac{R}{\lambda^2}
 =\frac p\lambda-(p-1)\frac{|a|^2}{\lambda^2}\\
 &\geq 1+p\left(\frac1\lambda-1\right).
\end{align*}
Thus $j(\mu_j^{-1}-1)$ strictly decreases. The other branch satisfies
\[
 j\bigl((j\nu_D)^{-1}-1\bigr)=\nu_D^{-1}-j.
\]
By \eqref{eq:branches}, $j(s_j^{-1}-1)$ is the maximum of these two strictly decreasing quantities, and is positive because $\mu_j<1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:order}]
Choose realizing data at $j$, using Proposition~\ref{prop:realization} also for $j=2$. These same data are admissible at $k$. Hence $a_k\geq s_k(I,h)$ and $a_k<1$ by attainment and Lemma~\ref{lem:branches}. Proposition~\ref{prop:rescale} gives
\[
 0<k(a_k^{-1}-1)\leq k(s_k^{-1}-1)<j(a_j^{-1}-1).
\]
Taking consecutive indices and multiplying by positive denominators gives
\[
 a_{k+1}>\frac{(k+1)a_k}{k+a_k}
 =a_k+\frac{a_k(1-a_k)}{k+a_k},
\]
which is \eqref{eq:increment}. Taking $j=2$ and $a_2=1/T$ gives $a_k>k/(k+2(T-1))$. The function $t\tanh t$ is strictly increasing for $t>0$. Moreover,
\[
 e^{12/5}>\sum_{n=0}^{8}\frac{(12/5)^n}{n!}>11;
\]
so $(6/5)\tanh(6/5)>1$ and $T<6/5$. This gives \eqref{eq:explicit}.
\end{proof}

\begin{corollary}\label{cor:symmetry}
For $k\geq3$ the supremum $\Sigma_k$ is unchanged if only invariance under the rotation and sheet exchange is required. For a fixed $I$, at most one normalized admissible density (up to equality almost everywhere) maximizes $s_k(I,h)$ in this larger class. If it exists, it is even.
\end{corollary}

\begin{proof}
The reciprocal formulation of \eqref{eq:branches} is
\[
 \frac1{s_k(I,h)}
 =\max\left\{
 \sup_{v|_I=0,\ D(v)>0}\frac{B_h(v)}{kD(v)},
 \ \,\sup_{v\ne0}\frac{B_h(v)}{E_k(v)}
 \right\}.
\]
Both families of expressions are linear in $h$. This maximum is convex in $h$ and invariant under reflection $h(t)\mapsto h(-t)$: in the odd branch use $v(t)\mapsto v(-t)$, and in the other branch use $v(t)\mapsto\overline{v(-t)}$, which preserves the absolute values of all Fourier coefficients. Hence the even average of $h$ and its reflection has $s_k$ at least as large as that of $h$. The endpoint condition is preserved by averaging. Proposition~\ref{prop:realization} proves equality of the two global suprema.

Suppose $h_1,h_2$ maximize at the same fixed $I$. Their midpoint has the same optimal value. Choose a trace attaining an active reciprocal quotient at the midpoint; attainment follows from the compactness argument in Lemma~\ref{lem:branches}. Since this quotient is linear in $h$ and bounded above by the common optimal reciprocal value at $h_1$ and $h_2$, the same trace attains it at both. Subtract the Euler equations in that branch. Testing on the open free arc gives $(h_1-h_2)v=0$ there in the distributional sense, hence almost everywhere.

If the densities differ, their smoothness on the open free arc provides an open subarc on which $v=0$. On the corresponding free piece of the unit circle the harmonic extension of the original disk trace, either $v(k\theta)$ or $e^{i\theta}v(k\theta)$, has zero Dirichlet and Neumann data. For the Neumann assertion take a smooth test trace supported on this free piece and project it to the active rotation character. The projected support remains in the union of rotated free pieces, so it is allowed even in the odd problem. Orthogonality for both forms shows that the Euler equation with the projected test is the same as with the original test. The boundary term is zero there. Extending the harmonic function by zero across that arc gives a weakly harmonic function: the zero trace gives $H^1$ gluing and the zero weak normal derivative removes the boundary term. By interior regularity and harmonic unique continuation it vanishes identically. This contradicts positive boundary norm. Hence $h_1=h_2$ almost everywhere. Applying reflection proves the asserted evenness. This argument gives no uniqueness of the arc $I$.
\end{proof}

\section{Logarithmic energy}

We use the kernel
\[
 K(t)=-2\log|1-e^{it}|.
\]
Its constant Fourier coefficient is zero, and $K_n=1/|n|$ for $n\ne0$. These formulas follow by expanding $-2\log|1-\rho e^{it}|$ and letting $\rho\uparrow1$ in $L^1$. All convolutions use $m$. For real $f\in L^p(\T)$, $p>1$, set
\[
 U_f=K*f,\qquad \M(f)=\sum_{n\ne0}\frac{|f_n|^2}{|n|}.
\]
By the $H^{1/2}$ embedding, integration against $f$ is continuous on the trace space. Its restriction to mean-zero traces is therefore continuous for the norm $D^{1/2}$. Testing finite Fourier sums and passing to the limit gives $\M(f)<\infty$, $U_f\in H^{1/2}$ and
\begin{equation}\label{eq:dual}
 D(U_f)=\M(f)=\int fU_f\dd m,\qquad
 \left|\int (f-\textstyle\int f\dd m)v\dd m\right|
 \leq \sqrt{\M(f)D(v)}.
\end{equation}
The convolution itself is continuous by translation continuity of $K$ in $L^{p'}$, where $p'$ is the conjugate exponent.

We also need, for bounded $v\in H^{1/2}$,
\begin{equation}\label{eq:product}
 D(|v|^2)^{1/2}\leq 2\|v\|_\infty D(v)^{1/2}.
\end{equation}
Indeed the Fourier identity
\[
 D(v)=\iint_{\T^2}
 \frac{|v(t)-v(u)|^2}{|e^{it}-e^{iu}|^2}\dd m(t)\dd m(u)
\]
follows by applying Parseval to $v(u+t)-v(u)$ in $u$ and then Tonelli in $t$. For a monomial the integral of the squared divided difference is $|n|$, as follows from the finite geometric sum. For bounded traces apply $\bigl||v(t)|^2-|v(u)|^2\bigr|\leq2\|v\|_\infty|v(t)-v(u)|$ to this formula.

Put
\begin{equation}\label{eq:Lb}
 L=-2\log\sin(\alpha/2),\qquad b=-2\log\cos(\alpha/2)
     =-\log(1-e^{-L}).
\end{equation}
The following complementary densities are defined on $[-\pi,\pi]$ and extended periodically; each is zero outside the indicated arc:
\begin{align}
 q(t)&=\frac{\cos(t/2)}
 {\sqrt{\sin^2(\alpha/2)-\sin^2(t/2)}} &&(|t|<\alpha),\label{eq:q}\\
 g(t)&=\frac{|\sin(t/2)|}
 {\sqrt{\sin^2(t/2)-\sin^2(\alpha/2)}} &&(\alpha<|t|\leq\pi).
 \label{eq:g}
\end{align}
The notation $g$ in this section denotes a density, not a metric. In particular it is even and obeys \eqref{eq:endpoint}.

\begin{lemma}\label{lem:equilibrium}
Both $q$ and $g$ have mass one and belong to $L^p$ for $1<p<2$. Set $P=U_q$, $U=U_g$. Then
\begin{equation}\label{eq:potentials}
 P|_I=L,\quad -2\log2\leq P\leq L,\quad D(P)=L,
 \qquad U|_F=b,\quad D(U)=b.
\end{equation}
For every admissible $h$,
\begin{equation}\label{eq:energygap}
 \M(h)=b+\M(h-g)\geq b.
\end{equation}
As $\alpha\downarrow0$, with absolute constants,
\begin{equation}\label{eq:smallarc}
 b\sim\frac{\alpha^2}{4},\qquad
 \|g-1\|_{3/2}=O(\alpha^{2/3}),\qquad
 \|U\|_2^2=O(\alpha^3).
\end{equation}
\end{lemma}

\begin{proof}
Write $s=\sin(\alpha/2)$. Under the change of variable $y=\sin(t/2)$ the measure $q\dd m$ becomes
\[
 \frac{\dd y}{\pi\sqrt{s^2-y^2}},\qquad -s<y<s.
\]
This has mass one. The endpoint singularities are inverse square roots. The density $g$ is the analogous density for the complementary arc, obtained by rotation through $\pi$ and replacement of $\alpha$ by $\pi-\alpha$. Hence the same statements hold for $g$.

Pairing the points $u,-u$ and using
\[
 |e^{it}-e^{iu}|\,|e^{it}-e^{-iu}|
 =4|\sin^2(t/2)-\sin^2(u/2)|
\]
gives, with $x=\sin(t/2)$,
\[
 P(t)=-2\log2-\frac2\pi\int_0^\pi\log|x-s\cos\phi|\dd\phi
 =\begin{cases}
 L,&|x|\leq s,\\
 L-2\operatorname{arcosh}(|x|/s),&|x|>s.
 \end{cases}
\]
For the integral on $[-s,s]$, write $x=s\cos\vartheta$ and factor the difference of two cosines into two sines; integration gives $\log(s/2)$ for the normalized logarithmic integral, using $\int_0^\pi\log(2\sin u)\dd u=0$. Outside the interval its derivative is $\sgn(x)/\sqrt{x^2-s^2}$ by the tangent half-angle substitution. Continuity at the endpoints fixes the constant. The lower bound in \eqref{eq:potentials} also follows from $K\geq-2\log2$. By \eqref{eq:dual}, $D(P)=\int qP\dd m=L$. Rotation gives the assertions for $U$. Now $h-g$ has integral zero and is supported on $F$, so $\int(h-g)U\dd m=0$. Polarizing the quadratic form $\M$ proves \eqref{eq:energygap}.

For small $\alpha$, formula \eqref{eq:g} gives
\[
 g(t)\leq C\sqrt{\frac{\alpha}{|t|-\alpha}}
 \quad(\alpha<|t|<2\alpha),\qquad
 0\leq g(t)-1\leq C\frac{\alpha^2}{t^2}
 \quad(2\alpha\leq|t|\leq\pi).
\]
For the first estimate use the product formula for the difference of the two squared sines; for the second use $g=(1-s^2/\sin^2(t/2))^{-1/2}$ and $s/|\sin(t/2)|\leq c<1$ in that region. Integration, including $I$ where $g=0$, gives $\int|g-1|^{3/2}\dd m=O(\alpha)$. Taylor expansion gives $b\sim\alpha^2/4$. On $I$ the rotated potential formula bounds $|U|$ by $b+2\operatorname{arcosh}(1/\cos(\alpha/2))=O(\alpha)$; on $F$ it equals $b=O(\alpha^2)$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{lem:bounds}
For admissible data put $s=s_k(I,h)$ and $M=\M(h)$. Then
\begin{equation}\label{eq:bounds}
 b\leq M\leq k(s^{-1}-1),\qquad
 \sqrt L\leq\sqrt M+\sqrt{k/s}.
\end{equation}
\end{lemma}

\begin{proof}
Test the even branch with the real trace $v=1+U_h/k$. The constant coefficient is one and $J(U_h)=0$. Hence $E_k(v)=1+M/k$. Cauchy--Schwarz for the probability measure $h\dd m$ gives $B_h(v)\geq(1+M/k)^2>0$. Thus $s\leq\mu_k\leq(1+M/k)^{-1}$. The lower bound for $M$ comes from \eqref{eq:energygap}.

For the odd branch let $v=L-P$. It vanishes on $I$ and $D(v)=L$. The variational inequality $sB_h(v)\leq kD(v)$ holds also when the boundary norm is zero. By \eqref{eq:dual} and Cauchy--Schwarz,
\[
 L\leq\left|\int hv\dd m\right|+\left|\int hP\dd m\right|
 \leq\sqrt{kL/s}+\sqrt{ML}.
\]
Since $L>0$, division by $\sqrt L$ proves the claim.
\end{proof}

\section{The sharp deficit}

For the remainder of this section $r=1/k$, $\delta=e^{-k/8}$, and
\begin{equation}\label{eq:Q}
 Q_r(w)=D(w)-r\|w\|_2^2,\qquad
 S=\sum_{n\ne0}\frac{|q_n|^2}{|n|-r},\qquad
 L_*=k-H(r).
\end{equation}
The quadratic form is positive on the mean-zero trace space, with $Q_r(w)\geq(1-r)D(w)$. Cauchy--Schwarz gives
\begin{equation}\label{eq:qdual}
 \left|\int qw\dd m\right|^2\leq SQ_r(w)\qquad(w_0=0).
\end{equation}
By Lemma~\ref{lem:equilibrium}, $\sum_{n\ne0}|q_n|^2/|n|=L$. Thus
\begin{equation}\label{eq:Scompare}
 0\leq L+H(r)-S
 =\sum_{n\ne0}\frac{r(1-|q_n|^2)}{|n|(|n|-r)}
 \leq Cr\alpha\qquad(0<\alpha<1).
\end{equation}
Indeed $q\dd m$ is a probability supported on $[-\alpha,\alpha]$; the double-integral expression for $|q_n|^2$ gives $0\leq1-|q_n|^2\leq C\min(n^2\alpha^2,1)$. Sum separately for $|n|\leq1/\alpha$ and $|n|>1/\alpha$, using $r\leq1/2$. All constants below are uniform for large $k$ and, where maximizing data occur, independent of their choice.

\begin{proposition}\label{prop:trial}
One has
\begin{equation}\label{eq:trial}
 k(a_k^{-1}-1)\leq e^{-L_*}(1+C\delta)
\end{equation}
for a constant $C$ and all sufficiently large $k$.
\end{proposition}

\begin{proof}
Choose the unique $\alpha\in(0,\pi)$ for which $L=L_*-\delta$, and use the density $g$ of \eqref{eq:g}. Since $H(r)=O(r)$, we have $\alpha=O(e^{-k/2})$. Also,
\begin{equation}\label{eq:btrial}
 b=-\log(1-e^{-L})=e^{-L_*}(1+O(\delta)).
\end{equation}
Write $v=a+w$, $w_0=0$. By H\"older's inequality, the embedding $H^{1/2}\hookrightarrow L^6$, and \eqref{eq:smallarc},
\begin{align}
 |B_g(v)-\|v\|_2^2|&\leq\varepsilon(|a|^2+D(w)),\label{eq:normerr}\\
 B_g(w)&\leq\|w\|_2^2+\varepsilon D(w),
 \qquad \varepsilon=C_0\alpha^{2/3}.
\end{align}
Here $C_0$ is independent of $\alpha$.

If $v|_I=0$, then $a=-\int qw\dd m$. By \eqref{eq:qdual} and \eqref{eq:Scompare},
\[
 |a|^2\leq(k-\delta)Q_r(w).
\]
Therefore
\[
 kD(v)-\|v\|_2^2=kQ_r(w)-|a|^2
 \geq\delta(1-r)D(w).
\]
Since $|a|^2\leq kD(w)$ and $\varepsilon(k+1)=o(\delta)$, the error in \eqref{eq:normerr} is absorbed by this lower bound. Thus $kD(v)\geq B_g(v)$ for every allowed odd trace, and $k\nu_D\geq1$.

For the even character, expand $B_g(a+w)$ and use the second estimate in \eqref{eq:normerr}. Formula \eqref{eq:J} then gives
\[
 B_g(v)-E_k(v)\leq 2\Rea\left(\bar a\int gw\dd m\right)
 -\sum_{n\ne0}d_n|w_n|^2,
 \qquad d_n=k|n|+\sgn(n)-1-\varepsilon|n|.
\]
For large $k$ all $d_n\geq(k-2-\varepsilon)|n|>0$. The Fourier expression for the linear functional is justified by \eqref{eq:dual}; completion of squares, first in finite sums and then in the trace norm, yields
\begin{equation}\label{eq:squares}
 B_g(v)-E_k(v)\leq |a|^2\sum_{n\ne0}\frac{|g_n|^2}{d_n}.
\end{equation}
The comparison
\[
 \left|\frac1{d_n}-\frac1{k|n|}\right|
 \leq\frac C{k^2}\left(\frac{\varepsilon}{|n|}+\frac1{n^2}\right)
\]
and \eqref{eq:smallarc} now imply
\begin{align*}
 \sum_{n\ne0}\frac{|g_n|^2}{d_n}
 &\leq \frac bk+\frac C{k^2}(\varepsilon b+\|U\|_2^2)\\
 &\leq \frac bk(1+C'\delta).
\end{align*}
We used $\M(g)=b$ and Parseval for $U$, so $\|U\|_2^2=\sum_{n\ne0}|g_n|^2/n^2$; its ratio to $b$ is $O(\alpha)$. Since $E_k(v)\geq |a|^2$, \eqref{eq:squares} bounds the reciprocal even quotient by $1+(b/k)(1+C'\delta)$, uniformly in $v\ne0$.

The minimum of the two branches is at least the reciprocal of this last bound. Taking the maximum over admissible densities and using \eqref{eq:btrial} proves \eqref{eq:trial}.
\end{proof}

\subsection{An obstruction for any maximizing density}

Fix any maximizing data $(I,h)$, so $s_k(I,h)=a_k$. The variables $L,b,\alpha,P,q,S$ now refer to these data. Write $M=\M(h)$. Equations \eqref{eq:bounds} and \eqref{eq:trial} give
\begin{equation}\label{eq:rough}
 M=O(e^{-k}),\qquad \alpha=O(e^{-k/2}),\qquad L=k+O(1).
\end{equation}
For completeness, $e^{-L}\leq b\leq M$ implies $L\geq k-O(1)$ and $\sin(\alpha/2)=O(e^{-k/2})$. Also $a_k^{-1}-1=O(e^{-k}/k)$, so the second inequality of \eqref{eq:bounds} yields
\[
 L\leq (\sqrt M+\sqrt{k/a_k})^2=k+o(1).
\]
No uniform $L^p$ bound for the maximizing densities is assumed.

\begin{lemma}\label{lem:obstruction}
For every such maximizing datum and all sufficiently large $k$,
\begin{equation}\label{eq:Supper}
 S\leq k+C\delta.
\end{equation}
\end{lemma}

\begin{proof}
The Riesz vector for the functional in \eqref{eq:qdual} is
\[
 Y(t)=\sum_{n\ne0}\frac{q_n}{|n|-r}e^{int}=P(t)+R(t),
 \qquad
 R(t)=\sum_{n\ne0}\frac{rq_n}{|n|(|n|-r)}e^{int}.
\]
It is real, has zero mean, and $Q_r(Y)=\int qY\dd m=S$. The series for $R$ satisfies $\|R\|_{H^1}\leq Cr$, since $|q_n|\leq1$ and the derivative coefficients are bounded by $Cr/|n|$. In particular $R$ has a continuous representative. By \eqref{eq:rough} and \eqref{eq:Scompare}, $S=k+O(1)$ and $D(Y)\leq S/(1-r)=O(k)$.

For $v_0^*=S-Y$ we have $\int qv_0^*\dd m=0$. Orthogonality to constants yields the exact identity
\begin{equation}\label{eq:exact}
 \|v_0^*\|_2^2-kD(v_0^*)=S^2-kQ_r(Y)=S(S-k).
\end{equation}
It is important that $v_0^*$ is not necessarily an odd admissible trace. We correct it on the entire seam.

Choose a smooth cutoff $\chi$ equal to one on $[-\alpha,\alpha]$, supported on $[-2\alpha,2\alpha]$, with $0\leq\chi\leq1$ and $|\chi'|\leq C/\alpha$. Let
\[
 c=\int qR\dd m=S-L,\qquad z=\chi(c-R),\qquad v=v_0^*-z.
\]
The identity $P=L$ on $I$ proves $v|_I=0$. For $|t|\leq2\alpha$, the fundamental theorem of calculus and Cauchy--Schwarz give
\[
 |R(t)-c|\leq\int q(u)|R(t)-R(u)|\dd m(u)
 \leq C\sqrt\alpha\|R'\|_2\leq Cr\sqrt\alpha.
\]
Therefore
\begin{equation}\label{eq:z}
 \|z\|_\infty\leq Cr\sqrt\alpha,\quad
 \|z\|_2\leq Cr\alpha,\quad
 \|z'\|_2\leq Cr,\quad
 D(z)\leq\|z\|_2\|z'\|_2\leq Cr^2\alpha.
\end{equation}
The bound for the derivative follows from the product rule, the size of the support, and $\|R'\|_2\leq Cr$; the last inequality is Fourier Cauchy--Schwarz.

Since $D(v_0^*)=O(k)$, the polarization inequality for $D$ implies
\[
 k|D(v)-D(v_0^*)|\leq k\{2\sqrt{D(v_0^*)D(z)}+D(z)\}
 =O(\sqrt{k\alpha}).
\]
Furthermore $\|v_0^*\|_\infty+\|v\|_\infty=O(k)$ by the bounds for $P$ and $R$. Combining this with the first bound in \eqref{eq:z} gives $|\|v\|_2^2-\|v_0^*\|_2^2|=O(\sqrt\alpha)$. It follows that $D(v)=O(k)$.

Our next estimate uses only $M$, not a bound on the density $h$. Applying \eqref{eq:dual} to $f=h$ and $|v|^2$, then \eqref{eq:product}, gives the two-sided bound
\[
 |B_h(v)-\|v\|_2^2|
 \leq2\sqrt M\,\|v\|_\infty\sqrt{D(v)}
 \leq Ck^{3/2}\sqrt M.
\]
Since $v$ vanishes on the seam, the odd variational inequality is $B_h(v)\leq kD(v)/a_k$; it holds even if $B_h(v)=0$. Substitute in \eqref{eq:exact}, using the cutoff errors just estimated:
\begin{align*}
 S(S-k)&\leq k(a_k^{-1}-1)D(v)
 +C(\sqrt{k\alpha}+k^{3/2}\sqrt M)\\
 &\leq C'\delta.
\end{align*}
The last step follows from \eqref{eq:trial} and \eqref{eq:rough}; each error is in fact $o(\delta)$. Since $S=k+O(1)>0$, division proves \eqref{eq:Supper}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:asymp}]
Combining \eqref{eq:Scompare}, \eqref{eq:rough}, and \eqref{eq:Supper} gives $L\leq L_*+C\delta$. In view of \eqref{eq:bounds}, \eqref{eq:Lb}, and \eqref{eq:trial}, we obtain the chain
\begin{equation}\label{eq:squeeze}
 e^{-L_*}(1-C\delta)\leq e^{-L}\leq b\leq M
 \leq k(a_k^{-1}-1)\leq e^{-L_*}(1+C\delta).
\end{equation}
As $a_k=1+O(e^{-k}/k)$ and $1-a_k=a_k(a_k^{-1}-1)$, this proves \eqref{eq:sharp}. For the expansion, expand $r/(n(n-r))$ into a geometric series; the positive double series may be interchanged, yielding \eqref{eq:H}. Thus
\[
 H(1/k)=\frac{\pi^2}{3k}+\frac{2\zeta(3)}{k^2}+O(k^{-3}),
\]
and its exponential gives \eqref{eq:expansion}. Dividing successive deficits in \eqref{eq:sharp} gives limit $e^{-1}$, and subtraction proves \eqref{eq:ratio}.
\end{proof}

\section{The boundary density at a seam}

For each $k$ select any maximizing data $(I_k,h_k)$, with seam centered at zero and half-length $\alpha_k$ in the period variable. Denote by $g_k$ the density \eqref{eq:g} at $\alpha=\alpha_k$.

\begin{corollary}\label{cor:profile}
Independently of the choice of maximizing data,
\begin{align}
 \alpha_k&=2\exp\left(-\frac k2+\frac{H(1/k)}2\right)
 (1+O(e^{-k/8})),\label{eq:width}\\
 \sum_{n\ne0}\frac{|(h_k)_n-(g_k)_n|^2}{|n|}
 &=O(e^{-9k/8}).\label{eq:profiledist}
\end{align}
For every $\varphi\in C_c^\infty(\R)$,
\begin{equation}\label{eq:weak}
 \lim_{k\to\infty}\int_{\R}\varphi(x)h_k(\alpha_kx)\dd x
 =\int_{|x|>1}\varphi(x)\frac{|x|}{\sqrt{x^2-1}}\dd x.
\end{equation}
Here $h_k$ is evaluated using its periodic representative; the identity is independent of its values on null sets.
\end{corollary}

\begin{proof}
The two ends of \eqref{eq:squeeze} show that $L=L_*+O(\delta)$. Hence $\alpha=2\arcsin(e^{-L/2})$ gives \eqref{eq:width}. By \eqref{eq:energygap} the left side of \eqref{eq:profiledist} is $M-b$. Bounds \eqref{eq:squeeze} show that $0\leq M-b\leq C e^{-L_*}\delta=O(e^{-9k/8})$.

For a fixed test function $\varphi$, the function $\psi_k(t)=\varphi(t/\alpha_k)$ on $[-\pi,\pi]$ extends smoothly and periodically for large $k$. The scaling gives $\|\psi_k\|_2=O(\sqrt{\alpha_k})$ and $\|\psi_k'\|_2=O(\alpha_k^{-1/2})$, hence $D(\psi_k)\leq\|\psi_k\|_2\|\psi_k'\|_2=O(1)$. The mass of $h_k-g_k$ is zero. By changing variables and using \eqref{eq:dual} and \eqref{eq:profiledist},
\[
 \left|\int_{\R}\varphi(x)(h_k-g_k)(\alpha_kx)\dd x\right|
 \leq\frac{2\pi}{\alpha_k}\sqrt{\M(h_k-g_k)D(\psi_k)}
 =O(e^{-k/16}).
\]
Finally, on compact $x$-intervals $g_k(\alpha_kx)$ vanishes for $|x|<1$ and tends to $|x|/\sqrt{x^2-1}$ for $|x|>1$. The estimates in Lemma~\ref{lem:equilibrium} bound these functions near $|x|=1$ by $C(|x|-1)^{-1/2}$ and away from the switches by a uniform constant on the compact interval. Dominated convergence proves \eqref{eq:weak}.
\end{proof}

The angular half-width on the uniformizing disk is $\alpha_k/k$. Formula \eqref{eq:weak} is a statement about normalized boundary arclength in that conformal coordinate. It does not identify the Euclidean neck radius of the embedded surface; for this one would need additional estimates on the embedding. Uniqueness of the maximizing conformal parameter $\alpha_k$ also remains open here.

\section*{Statement on the use of generative AI}
During the preparation and revision of this manuscript, ChatGPT (OpenAI) was used to assist with language, exposition, and the checking and refinement of portions of the mathematical arguments. The author is responsible for the mathematical content and the final version of the manuscript.

\end{document}